\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Guarding Finite Point Sets in the Plane},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Guarding Finite Point Sets in the Plane}
\author{Samuel Korsky}
\date{December 6, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent How many points of a finite planar set must be chosen as guards so that every remaining point sees a guard? We prove that every noncollinear set of $n$ points can be guarded by $O(n^{1/3})$ of its points and that, for some absolute $c>0$ and every sufficiently large $n$, there is a set requiring at least $n^c$ guards. The lower bound disproves a logarithmic conjecture of O'Rourke.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $S$ be a finite set of points in the plane. Two distinct points of $S$ \emph{see} each other if their open line segment contains no point of $S$. A set $G\subseteq S$ \emph{guards} $S$ if every point of $S\setminus G$ sees a point of $G$. Write $\gamma(S)$ for the smallest size of such a set. For $n\ge3$, let $g(n)$ be the maximum of $\gamma(S)$ over all noncollinear sets $S$ of $n$ points. If no three points are collinear, a single guard suffices. If all $n$ points lie on a line, a guard covers itself and its immediate neighbors, and choosing every third point with a suitable starting point gives exactly $\lceil n/3\rceil$ guards.

\begin{theorem}\label{thm:main}
There are absolute constants $c,C>0$ such that, for all sufficiently large $n$,
\[
 n^c\le g(n)\le Cn^{1/3}.
\]
\end{theorem}

O'Rourke~\cite[Section~10.4]{orourke} traces the guarding question to Moser in 1966. Moser conjectured a logarithmic upper bound for the square lattice, and O'Rourke proposed that $g(n)=O(\log n)$ for arbitrary noncollinear sets. The lattice case has a simple arithmetic description. Two distinct points of $[m]^2$, where $[m]=\{1,\ldots,m\}$, see each other precisely when their coordinate differences are relatively prime. Abbott~\cite{abbott} used the Chinese remainder theorem and a greedy covering argument to prove that, for sufficiently large $m$,
\[
 \frac{\log m}{2\log\log m}<\gamma([m]^2)<4\log m.
\]
Adhikari and Balasubramanian~\cite{ab} improved the upper bound, and Chen and Cheng~\cite{cc} obtained the lower bound with the sharp leading constant. Adhikari and Granville~\cite{ag} proved a matching upper bound with guards inside the grid. Thus
\[
 \gamma([m]^2)\sim\frac{\pi^2}{6}\,\frac{\log m}{\log\log m}.
\]

For a general point set, the graph joining pairs of mutually visible points is its \emph{visibility graph}, and $\gamma(S)$ is the domination number of this graph. Himmel, Hoffmann, Kunz, Froese and Sorge~\cite{himmel} revisited O'Rourke's conjecture and proved that $\lfloor\delta/2\rfloor+1$ guards suffice when the set is noncollinear and the minimum degree of its visibility graph is $\delta$. A sample of $k$ points chosen uniformly and independently misses a given point with probability at most $\exp(-k(\delta+1)/n)$. Taking $k=\lceil 2n\log n/(\delta+1)\rceil$ gives positive probability of guarding every point. Combining the two bounds gives $g(n)=O(\sqrt{n\log n})$.

The lower bound shows that the most difficult noncollinear configurations require polynomially more guards than square grids of comparable size. For the upper bound, we estimate how many points are likely to remain uncovered after a random sample of guards. A theorem of Lund, Pham and Thu~\cite{lpt}, deduced from the Szemer\'edi--Trotter incidence theorem, bounds the number of points that see few others, provided every line contains less than a fixed proportion of the set. A closest point off such a line sees every point of $S$ on it.

The lower bound requires a way to put points between many pairs while controlling what those added points can see when chosen as guards themselves. We use a tower of totally real number fields from work of Hajir, Maire and Ramakrishna~\cite{hmr}, in the form used by Alon et al.\ in their account of the unit distance problem~\cite{alon}. Related towers appear in the work of Bloom, Sawin, Schildkraut and Zhelezov on sums and products over the reals~\cite{bssz}. Here the role of the tower is that a single fixed prime gives $d$ independent congruences in a field of degree $d$. We use them to specify $3^d$ choices of a target. Each guard can cover only an exponentially small proportion of these choices, while the construction fits in a set of size exponential in $d$. The sharp order of $g(n)$ remains open.

\section{The upper bound}\label{sec:upper}

Fix a noncollinear set $S$ of $n$ points. For $v\in S$, let $D(v)$ be one plus the number of other points visible from $v$. Thus $D(v)$ counts the possible guards for $v$, including $v$ itself. Every line through $v$ and another point of $S$ contributes at least one visible point, by taking a nearest point on that line.

We use the real-plane radial projection theorem of Lund, Pham and Thu~\cite[Theorem~1.9]{lpt}. There are absolute constants $\alpha,\beta,A>0$ with the following property. If every line contains fewer than $\alpha n$ points of $S$ and $0<t\le\beta n$, at most $At^2/n$ points $v\in S$ determine fewer than $t$ distinct lines with the rest of $S$. Every $v$ with $D(v)\le t$ has this property. For $t>\beta n$, the trivial bound $n\le\beta^{-2}t^2/n$ suffices.

Suppose instead that a line $\ell$ contains at least $\alpha n$ points of $S$. Choose a point of $S\setminus\ell$ nearest to $\ell$ and make it a guard. It sees every point of $S\cap\ell$, since the interior of each joining segment lies strictly closer to $\ell$. For any $v\in S\setminus\ell$, the lines joining $v$ to the points on $\ell$ are distinct, so $D(v)\ge\alpha n$.

In either case, after selecting at most one guard, the set $T$ of points still to be guarded satisfies
\[
 F(t):=\bigl|\{v\in T:D(v)\le t\}\bigr|\le C_0\,t^2/n\qquad(t\ge0)
\]
for an absolute $C_0$. Indeed, in the case of the line $\ell$ we have $F(t)=0$ for $t<\alpha n$ and $F(t)\le n$ thereafter. Choose each point of $S$ independently as a guard with probability $q=n^{-2/3}$, then make every uncovered point a guard. A point $v\in T$ is still uncovered after the random choice with probability $(1-q)^{D(v)}\le e^{-qD(v)}$. The expected number of uncovered points is at most
\[
 \sum_{v\in T}e^{-qD(v)}
 =\int_0^\infty q e^{-qt}F(t)\,dt
 \le \frac{C_0}{n}\int_0^\infty q e^{-qt}t^2\,dt
 =\frac{2C_0}{nq^2}.
\]
The expected total number of guards is at most $1+nq+2C_0/(nq^2)=O(n^{1/3})$. Some choice therefore gives the upper bound in Theorem~\ref{thm:main}.

\section{The lower bound}\label{sec:lower}

We construct the points using triples of algebraic integers. In a fixed real embedding, a triple $U=(u_1,u_2,u_3)$ with $u_3>0$ represents the point $[U]=(u_1/u_3,u_2/u_3)$. If $U,V$ represent distinct points and $A,B$ are positive, then $[AU+BV]$ lies strictly between $[U]$ and $[V]$. Its affine weights are proportional to $Au_3$ and $Bv_3$. Our task is to choose the finite set so that it contains such an intermediate point for most choices of $V$, whatever the guard $[U]$.

\subsection{Short solutions to congruences}\label{sec:short}

We use the following consequence of the tower theorem of Hajir, Maire and Ramakrishna~\cite{hmr}, as stated by Alon et al.~\cite[Proposition~2.3]{alon}. There is an absolute $D\ge2$ and a tower of totally real number fields $K$ with $\sqrt{|\Delta_K|}\le D^d$, where $d=[K:\Q]$ and $\Delta_K$ is the discriminant. Infinitely many rational primes split completely in every field of the tower. The finite Galois extensions in this construction have unbounded degrees that are powers of two. Their Galois groups have subgroup chains with each successive index equal to two, and intermediate fields inherit the discriminant bound. We may therefore take a field for every $d=2^k$.

Put $L=16D^4$. Fix one of the completely split primes $p$ so large that $p^{1/200}>2L$. Both $L$ and $p$ are fixed as $d$ grows. Write $\OO$ for the ring of integers of $K$. Complete splitting means that $p\OO$ is a product of $d$ distinct prime ideals $\pp_1,\ldots,\pp_d$, each with residue field $\F_p$. Thus the Chinese remainder theorem gives
\begin{equation}\label{eq:crt}
 \OO/p\OO \simeq \prod_{i=1}^d \OO/\pp_i \simeq \F_p^d.
\end{equation}
We write $x(i)$ for the residue of $x$ at $\pp_i$, also entry by entry for a triple. An element is divisible by $p$ in $\OO$ exactly when all $d$ residues are zero.

For $x\in K$, let $\norm{x}=\max_{\sigma}|\sigma(x)|$, where $\sigma$ runs over the $d$ real embeddings. Their joint image of $\OO$ is a lattice in $\R^d$ of covolume $\sqrt{|\Delta_K|}\le D^d$. For nonzero $x\in\OO$, the absolute value of its field norm is $\prod_\sigma|\sigma(x)|=[\OO:x\OO]$, a positive integer. In particular $\norm{x}\ge1$. If $x(i)=0$ at $r$ indices, then reduction at those indices maps $\OO/x\OO$ onto $\F_p^r$, so
\begin{equation}\label{eq:norm}
 p^r\le [\OO:x\OO]\le \norm{x}^d.
\end{equation}

\begin{lemma}\label{lem:lift}
Let $1\le m\le3$ and $x_1,\ldots,x_m\in\OO/p\OO$. There exist $a,b_1,\ldots,b_m\in\OO$ with $a\ne0$ such that
\[
 b_j\equiv ax_j\pmod{p\OO},\qquad \norm a\le L,\qquad \norm{b_j}\le p/2\qquad(1\le j\le m).
\]
Moreover, $a(i)\ne0$ at all but $d/100$ indices.
\end{lemma}

\begin{proof}
The congruences define a sublattice of $\OO^{m+1}$ of index $p^{md}$, since the $m$ differences $b_j-ax_j$ can take arbitrary residues. Its covolume is at most $(D^{m+1}p^m)^d$. By the box form of Minkowski's theorem, a box centered at the origin in $\R^h$ contains a nonzero lattice point if its volume exceeds $2^h$ times the covolume. Indeed, two points of the half-sized box then have the same image modulo the lattice, and their difference lies in the original box.

The box defined by the asserted bounds has volume $(2L p^m)^d$, which exceeds $2^{(m+1)d}(D^{m+1}p^m)^d$ since $L>2^mD^{m+1}$. It therefore contains a nonzero solution. If $a=0$, each $b_j$ is divisible by $p$ with $\norm{b_j/p}\le1/2$, forcing every $b_j=0$. Finally, \eqref{eq:norm} bounds the number of zeros of $a$ by $d\log_p L<d/100$.
\end{proof}

\subsection{Choosing the finite point set}\label{sec:set}

Fix one real embedding of $K$ and view $K^2$ in the plane through this embedding. Every $P\in K^2$ has a representative $U\in\OO^3$ with $u_3>0$, obtained by clearing denominators. Write $\norm U=\max_j\norm{u_j}$. When we form an intermediate point, its representing triple can have larger entries than the guard's triple. We will compensate by making more entries vanish modulo the primes over $p$. With this in mind, put
\begin{equation}\label{eq:height}
 z(U)=\sum_{i=1}^d \bigl|\{j\in\{1,2,3\}:u_j(i)=0\}\bigr|,\qquad H(P)=\min_{[U]=P}\norm U\,p^{-z(U)/(6d)},
\end{equation}
where the minimum ranges over the integral representatives with positive last coordinate. Since $0\le z(U)\le3d$, the factor multiplying $\norm U$ lies between $p^{-1/2}$ and $1$. The lattice has only finitely many points of bounded norm, so the minimum exists.

If $U$ and $V$ represent the same point, then $u_jv_k=u_kv_j$ for all $j,k$. Reducing these identities at an index where $U(i)\ne0$ shows that $V(i)$ is a scalar multiple of $U(i)$, possibly zero. The next lemma shows that a minimizing triple has a nonzero reduction at almost every index.

\begin{lemma}\label{lem:nonzero}
If $U$ attains the minimum in \eqref{eq:height}, then $U(i)=0$ at fewer than $d/100$ indices.
\end{lemma}

\begin{proof}
Let $I=\{i:U(i)=0\}$ and $b=|I|$. The elements of $\OO$ vanishing at all indices outside $I$ form a lattice of index $p^{d-b}$ by \eqref{eq:crt}. The box theorem gives a nonzero element $a$ in this lattice with $\norm a\le 2D p^{1-b/d}$. At every index either $a$ or the whole triple $U$ vanishes, so $U'=aU/p$ is integral. Change its sign if necessary to make its last coordinate positive.

At each $i\notin I$, the proportionality observation shows that every zero entry of $U(i)$ stays zero in $U'(i)$. At the remaining $b$ indices we lose at most three zeros each. Thus $z(U')\ge z(U)-3b$, and minimality of $U$ gives
\[
 1\le\frac{\norm{U'}p^{-z(U')/(6d)}}{\norm{U}p^{-z(U)/(6d)}}\le 2D\,p^{-b/d}p^{3b/(6d)}=2D\,p^{-b/(2d)}.
\]
It follows that $b\le2d\log_p(2D)<d/100$, by the choice of $p$.
\end{proof}

For $M>0$, every point with $H(P)\le M$ has an integral representative of norm at most $M\sqrt p$. Distinct algebraic integers are at distance at least one in the maximum norm, since their difference is a nonzero algebraic integer. Packing unit cubes about their images shows that at most $(2R+1)^d$ algebraic integers have norm at most $R$. Consequently
\begin{equation}\label{eq:count}
 \bigl|\{P\in K^2:H(P)\le M\}\bigr|\le(2M\sqrt p+1)^{3d}.
\end{equation}
Set $M_0=3p^2$ and $B=(2M_0\sqrt p+2)^3$. For any integer $n\ge B^d$, take as $S$ the $n$ points of $K^2$ of smallest height $H$, breaking ties arbitrarily. This is possible by \eqref{eq:count} and the infinitude of $K^2$. The set contains every point of height at most $M_0$, including $(0,0),(1,0),(0,1)$. If $M$ is the largest height selected, then $M>M_0$ and every point of height strictly less than $M$ belongs to $S$.

\subsection{What one guard can see}\label{sec:guard}

For each word $s=(s_1,\ldots,s_d)\in\{1,2,3\}^d$ we choose a target $P_s\in S$. Let $e_1,e_2,e_3$ be the standard basis vectors of $\F_p^3$. Prescribe the triple $e_{s_i}$ at index $i$ for every $i$. By \eqref{eq:crt} this specifies three elements of $\OO/p\OO$. Apply Lemma~\ref{lem:lift} to them and put $V=(b_1+p,b_2+p,b_3+p)$. All its entries are positive in the chosen embedding, and $\norm V\le3p/2$. Hence $P_s=[V]$ has height less than $M_0$ and belongs to $S$. At all but $d/100$ indices, $V(i)$ is a nonzero multiple of $e_{s_i}$.

\begin{lemma}\label{lem:block}
For every $P\in S$ there is a word $r\in\{1,2,3\}^d$ with the following property. If $s$ agrees with $r$ in at least $d/6$ and at most $d/2$ positions, then $P_s\ne P$ and a point of $S$ lies strictly between $P$ and $P_s$.
\end{lemma}

\begin{proof}
Choose a minimizing representative $U$ of $P$. At each index with $U(i)\ne0$ choose a coordinate $r_i$ for which $u_{r_i}(i)\ne0$, and choose $r_i$ arbitrarily at the other indices. Fix a word $s$ as in the lemma and use its target representative $V$. By Lemma~\ref{lem:nonzero} and the construction of $V$, at most $2d/100$ indices fail one of the two conditions $U(i)\ne0$ and $V(i)\in\F_p^\times e_{s_i}$. Among the remaining indices there is a mismatch $r_i\ne s_i$, since there were at least $d/2$ mismatches. At such an index the $r_i$-th coordinate of $U(i)$ is nonzero and that of $V(i)$ is zero. The two nonzero triples are therefore not proportional, so $P\ne P_s$.

Let $J$ consist of the remaining indices where $r_i=s_i$. We have $|J|\ge d/6-2d/100>d/8$. For $i\in J$, the entry $u_{s_i}(i)$ is nonzero and $v_{s_i}(i)$ is the only nonzero entry of $V(i)$. Choose $x\in\OO/p\OO$ by prescribing
\[
 x(i)=-u_{s_i}(i)/v_{s_i}(i)\quad(i\in J),\qquad x(i)=0\quad(i\notin J).
\]
Lemma~\ref{lem:lift} with $m=1$ gives $a\ne0$ and $b_0$ with $b_0\equiv ax\bmod p\OO$, $\norm a\le L$ and $\norm{b_0}\le p/2$. Negate both if necessary so that $a>0$ in the chosen embedding, then put $b=b_0+p$. We still have $b\equiv ax\bmod p\OO$, and now $b>0$ and $\norm b\le3p/2$.

Take $W=aU+bV$. The point $[W]$ lies strictly between $P$ and $P_s$. At each $i\in J$ the coordinate $s_i$ becomes zero, and every other coordinate of $W(i)$ is $a(i)$ times the corresponding coordinate of $U(i)$. At each $i\notin J$ the entire triple reduces to $a(i)U(i)$. Thus every old zero is preserved, even where $a(i)=0$, and at least $|J|$ new zeros appear. Since $\norm U=H(P)p^{z(U)/(6d)}\le M p^{z(U)/(6d)}$ and $(3p/2)^2<M_0$, we obtain
\[
 \norm W\le L\norm U+(3p/2)^2\le (L+1)M p^{z(U)/(6d)},\qquad z(W)\ge z(U)+d/8.
\]
It follows from \eqref{eq:height} that $H([W])\le (L+1)M p^{-1/48}<M$. Hence $[W]\in S$, as required.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Choose $s$ uniformly from $\{1,2,3\}^d$. For any fixed guard, the number $X$ of agreements with its word $r$ is binomial with parameters $d$ and $1/3$. By Lemma~\ref{lem:block} the guard can cover $P_s$ only if $X<d/6$ or $X>d/2$. Applying Markov's inequality to $2^{-X}$ and $2^X$ gives
\[
 \Pr(X<d/6)+\Pr(X>d/2)\le \bigl(2^{1/6}\cdot 5/6\bigr)^d+\bigl(2^{-1/2}\cdot 4/3\bigr)^d\le 2\theta^d
\]
for an absolute $\theta<1$. If $k$ guards cover $S$, at least one covers $P_s$ for every word $s$, so $1\le 2k\theta^d$ by the union bound. This argument counts words and allows different words to give the same target point.

For any sufficiently large $n$, choose the power of two $d$ with $B^d\le n<B^{2d}$. Our noncollinear set has exactly $n$ points and requires at least $\tfrac12\theta^{-d}$ guards. Since $d>(\log n)/(2\log B)$ and $B,\theta$ are absolute constants, this is at least $n^c$ for some absolute $c>0$ and all sufficiently large $n$.
\end{proof}

\end{document}